\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs}
\usepackage[hmargin=1in,vmargin=0.90in]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={Poincaré's Trial Law of Gravitation Fails at First Order},pdfauthor={C. M. Hong},pdfstartview=FitH,pdfkeywords={Henri Poincaré, gravitation, Newtonian limit, invariants, optimal recovery, Pell equation, Lean 4}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\FN}{F_{\mathrm N}}

\newcommand{\norm}[1]{\lVert#1\rVert}
\title[Poincaré's trial law of gravitation]{Poincaré's Trial Law of Gravitation\\ Fails at First Order}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{29 December 2026 \quad\textnormal{DOI \href{https://doi.org/10.5281/zenodo.25734195}{10.5281/zenodo.25734195}}}
\begin{document}
\begin{abstract}
In his 1905 memoir Poincaré discarded a trial law of gravitation because it could give imaginary forces. We prove that even when the force is real, it fails the first-order Newtonian test. In the receiver's rest frame all three scalar invariants agree through first order in the source speed $b$, yet real solutions exist for $0<b<1$ only on two cones, where the force error is $b/\sqrt2+O(b^2)$. Over all noncollinear directions, the minimum error in the real part is $b/2+O(b^3)$. Nonzero collinear motion admits no solution. No separate nonzero rescaling of the invariants by functions of relative speed repairs both collinear directions. Within a specified linear family, compatibility in those two directions and uniqueness of the real force determine Poincaré's next law up to scale. We verify the mathematics in Lean 4.
\end{abstract}
\maketitle
\raggedbottom
\setlength{\abovedisplayskip}{7pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 1pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 1pt minus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt minus 1pt}

\section{The trial equations}
Poincaré dated his memoir July 1905. In \S9, immediately before equation (8), he writes \emph{nous satisferons à la loi de Newton, aux termes près de l'ordre du carré des vitesses} \cite[p.~172]{P}. He then discards (8) because the components may become imaginary. We ask how closely the equations determine the Newtonian force, even if only the real part of a complex solution is compared. This comparison is an algebraic test. It assigns no physical meaning to a complex force.

Write $x$ for the retarded displacement, $t=-\norm{x}$ for the emission time, $a$ for the receiver velocity and $v$ for the source velocity. Set $k_0=(1-\norm{a}^2)^{-1/2}$ and $k_1=(1-\norm{v}^2)^{-1/2}$. With $F=(X_1,Y_1,Z_1)$ and $T_1=F\cdot a$, the relevant invariants in (5) and (7) of \cite[pp.~169--170]{P} are
\[
\begin{aligned}
 A&=k_0(t-x\cdot a),& B&=k_1(t-x\cdot v),& C&=k_0k_1(1-a\cdot v),\\
 M&=k_0^2(F\cdot F-T_1^2),& N&=k_0(F\cdot x-T_1t),& P&=k_0k_1(F\cdot v-T_1).
\end{aligned}
\]
The fourth force invariant $k_0^2(F\cdot a-T_1)$ vanishes identically. Equation (8) prescribes
\begin{equation}\label{trial}
 M=B^{-4},\qquad N=A/B^2,\qquad P=(A-B)/B^3.
\end{equation}

Take the light speed, retarded separation and force constant to be one. Set $a=0$, $x=n$ with $\norm{n}=1$, and suppose the source moves uniformly. Write
\[
 b=\norm v<1,\quad w=n\cdot v,\quad q=\norm{v-wn},\quad
 \gamma=(1-b^2)^{-1/2},\quad d=\gamma(1+w)>0.
\]
Then $t=-1$, $T_1=0$, $k_0=1$, $k_1=\gamma$ and $(A,B,C)=(-1,-d,\gamma)$. Hence
\begin{equation}\label{system}
 F\cdot F=d^{-4},\qquad F\cdot n=-d^{-2},\qquad
 \gamma F\cdot v=-\frac{d-1}{d^3}.
\end{equation}
One light-time later the simultaneous displacement is exactly $R=n+v$. With $r=\norm R$ and Poincaré's sign convention \cite[p.~174]{P}, the comparison force is $\FN=-R/r^3$.

We test \eqref{trial} as written. Section~5 uses Poincaré's freedom to add second-order terms to explain why his next law succeeds. Appendices A and B treat measurement error and exact rational examples.

\newpage
\section{The real and complex solutions}
Extend the dot product bilinearly to $\C^3$, without conjugation. Put $E=\norm{\Re F-\FN}$. 

\begin{theorem}\label{sol}
Fix $n,v$ with $0<b<1$. If $q=0$ there is no solution, even over $\C$. For $q>0$, let $u=(v-wn)/q$ and $e=n\times u$. All solutions are
\begin{equation}\label{beta}
 F=-d^{-2}n+\beta(u\pm i e),\qquad
 \beta=\frac{d^2-(\gamma+1)d+1}{\gamma d^3q}.
\end{equation}
There is a real solution exactly when $d+d^{-1}=1+\gamma$. It is unique and the admissible directions form two cones at each speed. Uniformly over all noncollinear directions as $b\downarrow0$,
\begin{equation}\label{uniform}
 E=\frac{b^2}{2q}(1+O(b)),\qquad
 E=\frac b{\sqrt 2}+O(b^2)\quad\text{on either real cone}.
\end{equation}
In particular $E/b^2\to\infty$ uniformly over all noncollinear directions as $b\downarrow0$.
\end{theorem}
\begin{proof}
Write $F=-d^{-2}n+\tau$ with $\tau\cdot n=0$. The equations for $N$ and $P$ give
\[
 \gamma d^3\tau\cdot v=\gamma wd-d+1=d^2-(\gamma+1)d+1.
\]
For $q>0$ this fixes $\tau\cdot u=\beta$. The $M$ equation gives $\tau\cdot\tau=0$, so $(\tau\cdot e)^2=-\beta^2$. This proves \eqref{beta} in both directions.

The numerator vanishes precisely when $\gamma=d+d^{-1}-1$. Then $\gamma w=1-d^{-1}$ and
\[
 \gamma^2q^2=\gamma^2-1-(1-d^{-1})^2=(d-1)^2.
\]
For $q=0$ the equation for $\tau\cdot v$ forces the same vanishing, hence $d=\gamma=1$, contrary to $b>0$. Conversely, either positive reciprocal root of $d+d^{-1}=1+\gamma$ is realized by
\[
 \gamma v=(1-d^{-1})n+|d-1|u
\]
for any unit $u\perp n$. The squared length is $\gamma^2-1$. At rest the complex solutions are $-n+\tau$ with $\tau\cdot n=\tau\cdot\tau=0$, of which only $-n$ is real.

For the error write $\Re F-\FN=Xn+Yu$. Using $\gamma^2q^2=2\gamma d-d^2-1$ in \eqref{beta} gives
\begin{equation}\label{xy}
 X=\frac{1+w}{r^3}-\frac1{d^2},\qquad
 qY=\frac{1-\gamma^{-1}}{d^2}+\frac{q^2X}{1+w}.
\end{equation}
Since $r,d=1+w+O(b^2)$ and $q\le b$, we have $X=O(b^2)$ and $qY=b^2/2+O(b^3)$ uniformly. Thus $qE=\sqrt{q^2X^2+(qY)^2}=b^2/2+O(b^3)$, even for $q/b\to0$. On the cones $w/q=\pm d^{-1}$, hence $q=b/\sqrt2+O(b^2)$.
\end{proof}

Walter \cite[n.~35]{W} notes attraction from $N,P$ and identifies the sign ambiguity in $M$ as the difficulty. Nunes and Queirós \cite[pp.~15--16]{NQ} follow this reading. Here $N$ already fixes the radial sign. The real obstruction is that $M=N^2$ forces $\tau=0$, incompatible with $P$ off the two cones for $b>0$.

\newpage
\section{A sharp minimum over all directions}
\begin{theorem}\label{min}
For all sufficiently small $b>0$ the minimizing direction cosine $z=w/b$ is unique. It satisfies $z=2b+O(b^3)$, and
\begin{equation}\label{opt}
 \boxed{\displaystyle\min_{-1<z<1}E=\frac b2-\frac{13}8 b^3+O(b^5).}
\end{equation}
\end{theorem}
\begin{proof}
We first remove the singular factors from the squared error. Set $t=b^2$, $D=1-z^2$, $c=1+bz$, $\ell=\sqrt{1-t}$, so $r^2=c^2+tD$ and $d=c/\ell$. Define
\[
 U=\frac{1-t}{(1+\ell)c^2},\qquad
 V=\frac1{c^2}\left(1-D\frac{c^2+cr+r^2}{(c+r)r^3}\right).
\]
Factoring $c^3-r^3$ and using $1-\ell=t/(1+\ell)$ in \eqref{xy} gives
\[
 X=tV,\qquad qY=t(U+tDV/c).
\]
In particular, for $-1<z<1$,
\[
 J(b,z)=E^2/b^2=H(b,z)/D,\qquad H=(U+tDV/c)^2+tDV^2.
\]
All denominators defining $H$ are nonzero near $\{0\}\times[-1,1]$. The function is smooth there, with $H(0,z)=1/4$. Define
\[
 S=D\,\partial_z H+2zH,\qquad \partial_z J=S/D^2 .
\]
Since $S(0,z)=z/2$, compactness gives $\partial_z S>0$ throughout $[-1,1]$ for sufficiently small $b$. Thus any interior critical point is the unique global minimum, even among directions approaching the endpoints.

To locate the zero, put $z=by$. Now $c=1+ty$, $D=1-ty^2$ and $r^2=1+2ty+t$. For $1\le y\le3$ the quotient $W=(U-1/2)/t$ extends smoothly to $t=0$ by the identity
\[
 W=\frac{-(2\ell+1)/(1+\ell)^2-y(2+ty)}{2c^2}.
\]
Rationalizing twice gives $J(b,by)=1/4+tG$ and $E(b,by)/b=1/2+tL$, where
\[
 G=\frac{(W+DV/c)(U+tDV/c+1/2)+y^2/4}{D}+V^2,\qquad
 L=\frac{G}{\sqrt{1/4+tG}+1/2}.
\]
At $t=0$, $V=-1/2$ and $W=-3/8-y$. Hence
\[
 L(0,y)=G(0,y)=\frac{(y-2)^2}{4}-\frac{13}{8}.
\]
By smoothness and the mean value theorem, $L(t,y)=L(0,y)+O(t)$ and $\partial_y L(t,y)=(y-2)/2+O(t)$ uniformly on $[1,3]$. The derivative has opposite signs at the ends, so it vanishes at some $y=2+O(t)$. This gives a critical point of $J$ at $z=by$. The preceding monotonicity proves uniqueness. Substitution gives \eqref{opt}.
\end{proof}

The minimum concerns the real part of the algebraic solutions. Restricting to real forces changes the leading constant from $1/2$ to $1/\sqrt2$.

\newpage
\section{Why the force loses one order}
In the receiver's frame the Newtonian values of $(M,N,P)$ are
\[
 \bigl(r^{-4},-(1+w)/r^3,-\gamma(w+b^2)/r^3\bigr).
\]
They and the right sides of \eqref{system} both equal $(1-4w,-1+2w,-w)+O(b^2)$. The difficulty appears in recovering the transverse component. In the basis $(n,u,e)$ write $F=(x,y,z)$ and set $\alpha=\gamma w$, $s=\gamma q$. Then
\[
 N=x,\qquad P=\alpha x+sy,\qquad M=x^2+y^2+z^2.
\]
For $q>0$ the first two measurements alone give $y=(P-\alpha N)/s$. With $N$ fixed, an $O(b^2)$ error in $y$ therefore requires an $O(qb^2)$ error in $P$.

\begin{proposition}\label{precision}
Let $\alpha\in\R$ and $s>0$. Put $\rho=M-N^2-((P-\alpha N)/s)^2$. Real solutions exist exactly when $\rho\ge0$. For a planar target $(\xi,\zeta,0)$ put $\Delta N=N-\xi$ and $\Delta P=P-\alpha\xi-s\zeta$. Every real solution satisfies
\begin{equation}\label{identity}
 \norm{F-(\xi,\zeta,0)}^2=(\Delta N)^2+\frac{(\Delta P-\alpha\Delta N)^2}{s^2}+\rho .
\end{equation}
If $N=\xi$, $M=\xi^2+\zeta^2$ with $\zeta>0$, and $|\Delta P|\le\epsilon$ for $\epsilon\ge0$, the largest squared distance to this target is $\min\{4\zeta^2,\,2\zeta\epsilon/s\}$.
\end{proposition}
\begin{proof}
Elimination gives $z^2=\rho$ and \eqref{identity}. In the last assertion the squared distance is $2\zeta(\zeta-y)$ and $0\le\zeta-y\le\min(2\zeta,\epsilon/s)$. Equality is attained at $y=\zeta-\min(2\zeta,\epsilon/s)$ with $z=\sqrt{\zeta^2-y^2}$.
\end{proof}
For instance, set $s=\zeta=b\in(0,1)$ with $N,M$ exact. The largest squared distance is $\min(4b^2,2\epsilon)$. Hence \emph{every} compatible force lies within $b^2$ of the target precisely when $\epsilon\le b^4/2$. The unobserved component $z$ matters even with an exact norm. Appendix~A considers the distinct problem of estimating a planar vector.

\section{Which corrections recover Poincaré's next law?}
Poincaré permits additions proportional to $C-1$ and $(A-B)^2$ with coefficients depending on $A,B,C$ \cite[p.~172]{P}. Consider the restricted family
\begin{equation}\label{family}
 N=\nu(C)A/B^2,\qquad P=\bigl(\pi(C)A-\lambda(C)B\bigr)/B^3 .
\end{equation}
For smooth coefficients equal to one at $C=1$, these are permitted changes. We leave $M$ free. The result below needs no regularity at a fixed speed.

\begin{theorem}[Two-direction rigidity]\label{rigidity}
Fix $0<b<1$ and evaluate the coefficients at $C=\gamma$. The linear equations in \eqref{family} are compatible for both collinear directions if and only if
\[
 \pi=\nu,\qquad \lambda=\gamma\nu.
\]
Hence multiplying each right side of \eqref{trial} by a separate nowhere-zero function of $C$ can never work for both directions. Under the compatibility conditions, a unique real force exists at any given direction precisely for
\begin{equation}\label{corrected}
 M=\lambda^2/B^4-P^2,\qquad F=-\lambda(n+v)/d^3 .
\end{equation}
In particular, the normalization $\lambda=1$ forces Poincaré's equation~(11), and $\lambda=C$ gives his equation~(14).
\end{theorem}
\newpage
\begin{proof}
For $q=0$, $P=\gamma wN$ requires $\nu d(d-\gamma)=\lambda d-\pi$. The two distinct values $d=\gamma(1\pm b)$ satisfy $d^2-2\gamma d+1=0$. Thus
\[
 (\gamma\nu-\lambda)d=\nu-\pi
\]
at two points, giving the equivalence. Separate rescaling of $P$ forces $\pi=\lambda$, hence all three coefficients would vanish. For compatible data, direct substitution using $\gamma^2q^2=2\gamma d-d^2-1$ gives the force and squared norm in \eqref{corrected}. For $q>0$ the two projections fix its in-plane part. Any larger norm gives two choices of the remaining component and any smaller norm gives none. At $q=0$ the radial component alone is fixed, so uniqueness likewise requires zero residual length.
\end{proof}

\noindent\textbf{Covariant check.}
Use the Minkowski product with positive spatial part, null $X=(x,t)$ and unit timelike velocities $U_0,U_1$. Then $\langle X,U_0\rangle=-A$, $\langle X,U_1\rangle=-B$, $\langle U_0,U_1\rangle=-C$. In equation~(11) of \cite[p.~174]{P}, $f=k_0(F,T_1)=(X-(A/C)U_1)/B^3$. Taking products with $U_0,X,U_1,f$ gives, respectively,
\[
 0,\qquad \frac A{CB^2},\qquad P_*=\frac{A/C-B}{B^3},\qquad B^{-4}-P_*^2 .
\]
The correction is permitted since $A/C-B=(A-B)-(C-1)A/C$. Equation~(14) multiplies the force by $C$ \cite[p.~175]{P}. Both pass the stated test since $d-r=O(b^2)$ and $\gamma-1=O(b^2)$. The rigidity assertion is limited to \eqref{family}.

This recovers the later laws, including the one discussed by Katzir \cite[pp.~20--21]{K}, from the trial invariants. It makes no assumption about how Poincaré derived them.

\section{Formal verification}
The companion archive\par\nobreak\centerline{\texttt{\small Poincares\_Trial\_Law\_of\_Gravitation\_Fails\_at\_First\_Order\_Lean.zip}}\nobreak\noindent is available in the same Zenodo record as this paper (\href{https://doi.org/10.5281/zenodo.25734195}{10.5281/zenodo.25734195}). It uses Lean 4.28.0 and Mathlib v4.28.0. Start with \texttt{README.md} for build instructions and \texttt{Audit.lean} for the axiom check. The proofs begin with the equations in adapted orthonormal coordinates. Historical interpretation and the transcription of the physical model lie outside the formal statements.

\medskip
\vspace{3pt}\begin{center}\small
\renewcommand{\arraystretch}{1.14}\begin{tabular}{@{}ll@{}}
\toprule
Result & Selected Lean declarations in \texttt{Palermo}\\
\midrule
Classification & \texttt{solution}, \texttt{real\_iff}, \texttt{roots}, \texttt{realize}, \texttt{collinear}\\
Error estimates & \texttt{actual}, \texttt{uniform}, \texttt{cone\_rate}, \texttt{divergence}\\
Minimum & \texttt{global\_min}, \texttt{root\_rate}, \texttt{optimum}\\
Measurement errors & \texttt{precision}, \texttt{uncertainty}, \texttt{minimax}, \texttt{thresholds}\\
Correction & \texttt{rigidity}, \texttt{no\_rescale}, \texttt{law\_unique}, \texttt{covariant}\\
Approximation & \texttt{allowed}, \texttt{scalar\_and\_later}\\
Arithmetic & \texttt{arithmetic\_bridge}, \texttt{rational\_edge}, \texttt{rational\_sharp}\\
Rational parameter & \texttt{rational\_parameter}, \texttt{off\_edge}\\
\bottomrule
\end{tabular}
\end{center}\vspace{3pt}\medskip

\noindent The asymptotic statements are inequalities with a positive constant on a right neighborhood of zero. In particular, \texttt{optimum} proves uniqueness and bounds both remainders, of orders $b^3$ for the minimizing cosine and $b^5$ for the minimum error. The theorem \texttt{actual} identifies the quantity optimized by \texttt{optimum} with the Euclidean error in the real part of every noncollinear solution.

\bigskip
\smallskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}

\newpage
\appendix
\section{Optimal recovery from two noisy projections}
The question in \S4 was how far a compatible force could lie from a fixed target. Here the unknown vector is planar and an estimator may return any point. We use the worst-case formulation of optimal recovery \cite{F}. Call information $I$ even if $I(-x,-y)=I(x,y)$. Examples include the exact norm and any collection of quadratic measurements.

\begin{theorem}[Sharp recovery limit]\label{minimax}
Let $\alpha\in\R$, $s>0$ and $D_0,\eta,\epsilon\ge0$. A planar vector $(x,y)$ satisfies $x^2+y^2\le D_0^2$. An estimator receives $n,p$ satisfying $|n-x|\le\eta$, $|p-\alpha x-sy|\le\epsilon$, and arbitrary fixed even information $I(x,y)$ without noise. Over all estimators the least possible worst-case squared Euclidean error is
\begin{equation}\label{risk}
 \boxed{\displaystyle \min\left\{D_0^2,\ \eta^2+\left(\frac{\epsilon+|\alpha|\eta}{s}\right)^2\right\}.}
\end{equation}
\end{theorem}
\begin{proof}
The zero estimate gives the first bound. The estimate $(n,(p-\alpha n)/s)$ gives the second by the triangle inequality. For the lower bound take $|x|=\eta$ with $\alpha x=-|\alpha|\eta$ and $y=(\epsilon+|\alpha|\eta)/s$. If its length exceeds $D_0$, scale it down to length $D_0$. The resulting vector $h$ and $-h$ give the same admissible report $(0,0,I(h))$. For any answer $c$ the mean of the two squared errors is $\norm c^2+\norm h^2$. This proves sharpness, including the zero case.
\end{proof}

\smallskip
\noindent\textbf{Comparison with Proposition~\ref{precision}.}
Take $0<b<1$, $\alpha=0$, $s=b$ and exact $N$. In the planar problem with $D_0=b$, \eqref{risk} gives optimal error $\min(b,\epsilon/b)$. Thus error at most $b^2$ is possible precisely for $\epsilon\le b^3$. At $\epsilon=b^2$ even exact norm data leave error $b$. The threshold differs from $b^4/2$ because the estimator knows the vector is planar and only has to return one estimate.

\section{Rational test cases on the real cones}
A rational speed and a rational longitudinal velocity allow the real solutions of \eqref{system} to be tested by exact arithmetic. The first square below is the familiar condition for rational $\gamma$ in relativistic kinematics \cite{M}. The force equation supplies the second.

\begin{theorem}\label{arith}
Let $0<p<Q$ be integers. At speed $b=p/Q$ a real solution with $w\in\mathbb Q$ exists if and only if there are integers $h,k$ such that
\begin{equation}\label{squares}
 0<h<Q,\qquad h^2=Q^2-p^2,\qquad k^2=(Q-h)(Q+3h).
\end{equation}
Consequently $p^2\ge 2Q-1$. On the line $p^2=2Q-1$, a real solution with rational $w$ exists exactly when some integer $k$ satisfies
\begin{equation}\label{pell}
 k^2-2p^2=-1 .
\end{equation}
Infinitely many reduced speeds attain equality.
\end{theorem}
\begin{proof}
Suppose $w$ is rational. The real-cone condition, with $d=\gamma(1+w)$, gives
\[
 \frac1\gamma=w+\frac{1-b^2}{1+w}.
\]
Thus $h=Q/\gamma$ is rational with integral square and is therefore an integer. The quadratic for $d$ becomes
\[
 hd^2-(Q+h)d+h=0.
\]
Its discriminant $(Q-h)(Q+3h)$ is the square of the rational number $2hd-(Q+h)$, which must also be an integer. Conversely \eqref{squares} gives $\gamma=Q/h$ and $d=(Q+h+k)/(2h)>0$ since $(Q+h)^2-k^2=4h^2$. The construction in Theorem~\ref{sol} gives a real force with $w=d/\gamma-1$ rational.

Now $h\le Q-1$, so $p^2=Q^2-h^2\ge2Q-1$. Equality requires $h=Q-1$. At that value the discriminant is $4Q-3=2p^2-1$, giving \eqref{pell} in both directions. Starting at $(k,p)=(7,5)$, the recurrence
\[
 (k,p)\longmapsto(3k+4p,\,2k+3p)
\]
preserves \eqref{pell}, increases $p$ and keeps it odd. For $Q=(p^2+1)/2$, the identity $2Q-p^2=1$ proves coprimality.
\end{proof}

The bound follows from the first square alone. The second selects the admissible speeds, including the equality cases. The Pell equation \eqref{pell} is classical \cite{Ch}. The speeds $5/13$ and $29/421$ attain the bound, whereas $3/5$ fails the second test since $17$ is not a square.

\begin{proposition}[Rational parameter]\label{param}
A rational speed $0<b<1$ admits a real solution with rational $w$ if and only if there are rational numbers $\mu,\theta$ with
\[
 0<\mu<1,\qquad b=\frac{2\mu}{1+\mu^2},\qquad \mu^2+\theta^2=2.
\]
\end{proposition}
\begin{proof}
Given \eqref{squares}, put $\mu=p/(Q+h)$ and $\theta=k/p$. Then $0<\mu<1$ and
\[
 \mu^2=\frac{Q-h}{Q+h},\qquad \theta^2=\frac{Q+3h}{Q+h}=2-\mu^2.
\]
The formula for $b$ follows by substitution. Conversely, writing $b=p/Q$, put
\[
 h=Q\frac{1-\mu^2}{1+\mu^2},\qquad k=p\theta .
\]
Then $0<h<Q$, $h^2=Q^2-p^2$ and $k^2=(Q-h)(Q+3h)$. First $h$ and then $k$ are rational numbers with integer squares, hence integers. Theorem~\ref{arith} applies.
\end{proof}
For example, $(\mu,\theta)=(7/13,17/13)$ gives $b=91/109$, $h=60$ and $k=119$. This test case lies strictly above the bound. It illustrates why the Pell equation on its own cannot characterize all rational examples.


\bigskip
\begin{thebibliography}{9}
\bibitem{Ch} E. Choi, \href{https://doi.org/10.1155/2016/5189057}{Almost and nearly isosceles Pythagorean triples}, Int. J. Math. Math. Sci. (2016), article 5189057.
\bibitem{F} S. Foucart, \href{https://doi.org/10.1017/9781009003933.015}{Foundational results of optimal recovery}, in \emph{Mathematical Pictures at a Data Science Exhibition}, Cambridge University Press, 2022, 68--75.
\bibitem{K} S. Katzir, \href{https://doi.org/10.1007/0-8176-4454-7_2}{Poincaré's relativistic theory of gravitation}, in A. J. Kox and J. Eisenstaedt (eds.), \emph{The Universe of General Relativity}, Birkhäuser, 2005, 15--37.
\bibitem{M} N. S. Manton, \href{https://arxiv.org/abs/1406.3014}{Rational relativistic collisions}, arXiv:1406.3014 (2014).
\bibitem{NQ} C. de L. C. Nunes and W. P. de Queirós, \href{https://doi.org/10.53727/rbhc.v18i1.1041}{As hipóteses de Poincaré sobre a gravitação}, Rev. Bras. Hist. Ciênc. \textbf{18} (2025), e1041.
\bibitem{P} H. Poincaré, \href{https://henripoincarepapers.univ-nantes.fr/chp/hp-pdf/hp1906rp.pdf\#page=44}{Sur la dynamique de l'électron}, Rend. Circ. Mat. Palermo \textbf{21} (1906), 129--176.
\bibitem{W} S. Walter, \href{https://doi.org/10.1007/978-1-4020-4000-9_18}{Breaking in the 4-vectors: The four-dimensional movement in gravitation, 1905--1910}, in \emph{The Genesis of General Relativity}, Springer, 2007, 1118--1178. \url{https://doi.org/10.1007/978-1-4020-4000-9_18}.
\end{thebibliography}
\end{document}